\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.85in,centering,footskip=31pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Ternary palindromes as sums of antipalindromes},pdfauthor={Mingon Kim}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\A}{\mathcal A}
\newcommand{\G}{\mathcal G}
\newcommand{\D}{\mathcal D}
\newcommand{\vword}[1]{[#1]_3}
\newcommand{\cat}[1]{\texttt{#1}}
\newcommand{\lab}[1]{\textnormal{\texttt{#1}}}
\title{\vspace{-2.6em}\LARGE Ternary palindromes as sums of antipalindromes}
\author{Mingon Kim}
\date{21 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A positive integer is a ternary antipalindrome if each pair of opposite
digits in its base-three expansion sums to two. We prove that every
positive ternary palindrome is a sum of at most three ternary
antipalindromes, as conjectured by Dvo\v{r}\'akov\'a, Kruml and Ryz\'ak.
The bound is sharp. For a palindrome of length $n\geq 6$ we obtain three
summands, each of length between $n-4$ and $n$. The proof uses two
finite families of carry conditions. A list of 68 short words encodes
the full certificate for the induction.
\end{abstract}

\section{The question}

Write $\vword{w}$ for the value of a ternary word $w$, most significant
digit first. An expansion of a positive integer is always canonical,
so its first digit is nonzero. A palindrome has equal digits at opposite
positions. An antipalindrome has opposite digits whose sum is $2$,
including the middle digit paired with itself. Thus an odd-length
antipalindrome has middle digit $1$. For example,
\[
  \vword{102201}=\vword{102021}+\vword{20}+\vword{20}.
\]
Dvo\v{r}\'akov\'a, Kruml and Ryz\'ak \cite[p.~433, item (3)]{dkr}
conjectured the following bound and reported verification up to $10^8$.

\begin{theorem}\label{thm}
Every positive ternary palindrome is a sum of at most three positive
ternary antipalindromes. Three is best possible. If its length is
$n\geq 6$, one can use exactly three terms of lengths in $[n-4,n]$.
\end{theorem}

Repetition is allowed. Sharpness already occurs at $\vword{121}=16$.
The positive antipalindromes at most $16$ are $1,4,6,13$.
Neither one nor two of these can give $16$, whereas $6+6+4=16$.

Rajasekaran, Shallit and Smith \cite{rss,rsspre} use automata to
study sums of palindromes and, for a related problem, binary
antipalindromes. Here the target is itself a palindrome. This lets
us process its two ends with a single input digit. The main difficulty
is that the summands can start in different columns. We keep their
relative lengths fixed, but allow a separate correction at either end.
The argument concerns item (3) of \cite{dkr} only. The more general
conjecture in item (2) is not used.

\newpage
\section{Removing and restoring two digits}

Within a word we allow initial zeros and always retain its width.
Let $\A_t$ consist of the values of all antipalindromic words of width
$t$ with this convention. Then $\A_0=\{0\}$ and $\A_1=\{1\}$.
Writing $\D=\{0,1,2\}$, we have
\[
 \A_{t+2}=\{i3^{t+1}+3x+2-i:x\in\A_t,\ i\in\D\}.
\]
Write $B_t(x,i)$ for the displayed expression. The analogous operation
on a palindrome of width $m+4$ and value $p$ gives
$P_m(p,r)=r3^{m+5}+3p+r$. Both operations preserve the designated
symmetry, even when the newly adjoined left digit is zero.

A state $s=(a,b,c,U,L)$ has $a,b,c\in\{0,1,2,3,4\}$ and
$U,L\in\mathbb Z$. It \emph{succeeds} at $(m,p)$ if there are
$x\in\A_{m+a}$, $y\in\A_{m+b}$ and $z\in\A_{m+c}$ satisfying
\begin{equation}\label{hit}
              x+y+z+L=p+U3^m .
\end{equation}
Thus $4-a,4-b,4-c$ are the respective length deficits. For each
$r\in\D$ and each $(i,j,k)\in\D^3$, form
\begin{align}
 K&=(L+6-i-j-k-r)/3, \label{low}\\
 V&=3U+81r-i3^a-j3^b-k3^c. \label{high}
\end{align}
Keep $t=(a,b,c,V,K)$ if $K$ is integral and
$-81<V<3^a+3^b+3^c$. The latter restriction only shortens the
certificate. The proof needs sufficiency of the retained choices.

\begin{lemma}[Lifting]\label{lift}
If a retained $t$ succeeds at $(m,p)$, then $s$ succeeds at
$(m+2,P_m(p,r))$. When $i,j,k$ are positive, its three witnesses
are canonical positive antipalindromes.
\end{lemma}
\begin{proof}
Let $x,y,z$ witness the success of $t$. Set
$J=i3^a+j3^b+k3^c$. Wrap the three words using $i,j,k$ on
the left, respectively. The sum after wrapping, including $L$, is
\begin{align*}
 &B_{m+a}(x,i)+B_{m+b}(y,j)+B_{m+c}(z,k)+L\\
 &\qquad=3(x+y+z)+3^{m+1}J+6-i-j-k+L\\
 &\qquad=3p+3^{m+1}(V+J)+r\\
 &\qquad=P_m(p,r)+U3^{m+2}.
\end{align*}
The second equality uses $x+y+z+K=p+V3^m$ and \eqref{low}.
The last follows from \eqref{high}. The chosen left digits give
the assertion about canonical expansions.
\end{proof}

For instance, the opening example has $r=1$, $m=0$ and
$p=\vword{0220}=24$. Use $s=(4,0,0,0,0)$ and $(i,j,k)=(1,2,2)$.
Then $(V,K)=(-4,0)$, witnessed by $\vword{0202}=20$ and two
empty words. Wrapping these gives the stated decomposition of $316$.

\newpage
\section{An inductive family of conditions}

A \emph{group} $S$ is a finite set of states. It succeeds if at least
one member succeeds. A \emph{family} $\G$ of groups succeeds if
\emph{every} member succeeds. In particular, two groups may use
different witnesses for the same palindrome.

Let $F_r(S)$ be the union of all retained states $t$ from
\eqref{low}--\eqref{high} as $s$ ranges over $S$. Define $G_r(S)$
in the same way with $i,j,k\in\{1,2\}$. By Lemma~\ref{lift}, if
$T\subseteq F_r(S)$ and $T$ succeeds for the inner palindrome, then
$S$ succeeds for the wrapped one. This direction of inclusion
allows us to work with small groups.

For a set $D$ of deficit triples put
\[
  H(D)=\{(4-i,4-j,4-k,0,0):(i,j,k)\in D\}.
\]
Let $W$ consist of the 25 triples $0\leq i\leq j\leq k\leq4$
with $i\leq1$. The two zero corrections in $H(W)$ enforce the
desired exact sum. Use family $A$ for even width or middle digit $1$,
and family $B$ for odd width with middle digit $0$ or $2$.
Wrapping a pair never changes this choice.

\begin{proposition}\label{cert}
The families $\G_A,\G_B$ specified in Section~\ref{data} have these
three properties for each $X\in\{A,B\}$.
\begin{enumerate}
\item Every padded palindromic word of width four or five assigned to
$X$ makes $\G_X$ succeed at $(m,p)$, with $m$ the width minus four
and $p$ the value of the word.
\item For each $S\in\G_X$ and $r\in\D$, there exists $T\in\G_X$
with $T\subseteq F_r(S)$.
\item For $r=1,2$, there exists $T\in\G_X$ with
$T\subseteq G_r(H(W))$.
\end{enumerate}
\end{proposition}
The finite verification is given on the following two pages.

\begin{proof}[Proof of Theorem~\ref{thm} from Proposition~\ref{cert}]
For any padded palindrome of width at least four, the assigned
family succeeds. Indeed, part 1 starts the induction. To extend it
by two digits, fix any group $S$ in the family. Part 2 supplies a
group $T$ that succeeds by the induction hypothesis. Lifting shows
that $S$ succeeds. Since $S$ was arbitrary, this proves the assertion.

For a canonical palindrome of width $n\geq6$, remove the two outer
digits $r$. The remaining word therefore makes the assigned family
succeed. Part 3 and a final lift provide an exact sum in $H(W)$
whose three terms are canonical. Their deficits are between zero
and four. The 34 shorter cases are checked in Section~\ref{verify},
and sharpness was shown in Section~1.
\end{proof}

\paragraph{Recovering the summands.}
Starting at the outside, record a group inclusion for each digit pair
removed, beginning with part 3 and continuing with part 2. At width
four or five, choose a successful state in the last group. Traverse
the recorded inclusions in reverse. At each step, the current state
belongs to the indicated image, so it has a predecessor and a triple
of wrapping digits. Storing one such choice per image state suffices.
With these finite tables precomputed, this takes linear time in the
number of digits when writing the three strings into arrays.

\newpage
\section{The certificate}\label{data}
For a label $w=r_1\cdots r_\ell$ in Table~\ref{tab}, choose its
initial deficit set $D$ as follows. An exceptional label uses $W$.
Every other label uses $D_X$ for its family, where
\[
 D_A=\{(0,1,3),(1,1,2),(1,2,3)\},\qquad
 D_B=\{(0,2,3),(1,2,2)\}.
\]
Starting from $H(D)$, apply $G_{r_1}$ and then
$F_{r_2},\ldots,F_{r_\ell}$ in that order. The resulting set is
the group $S_X(w)$. In particular $S_A(\lab{10})=F_0(G_1(H(D_A)))$,
even though the label \cat{1} by itself is exceptional.
Labels encode sets. They impose no prefix condition on the number
being represented.

\begin{table}[h]
\centering
\caption{One group per label. Exception tests use the entire label.}
\label{tab}
\begin{tabular}{@{}cl@{}}
\toprule
Family & Labels\\
\midrule
$A$ & \texttt{1 2 11 110 10 12 20 21 22 111 112 1100 1101 1102}\\
    & \texttt{100 101 102 122 200 201 202 210 211 212 220 221 222}\\
    & \texttt{1110 11000 11010 11020 1000 1002 1012 1021 1022}\\
    & \texttt{2000 2200 2221 2222 10122 22210}\\
    & Exceptional labels\quad \texttt{1 2 11 110}\\[3pt]
$B$ & \texttt{1 2 10 11 12 20 21 22 100 101 102 112 120 121}\\
    & \texttt{200 202 210 220 221 222 1002 1020 1200 2000 2200 10022}\\
    & Exceptional labels\quad \texttt{1 2}\\
\bottomrule
\end{tabular}
\end{table}

Here are intermediate counts for checking the construction. For
each $r$, let $N_r$ count all ordered pairs $(S,T)$ of labelled
groups in the given family satisfying $T\subseteq F_r(S)$. A
single $S$ may have several choices. The verification checks
existence for each $S$ separately.
\begin{center}
\begin{tabular}{@{}crrrr rrr@{}}
\toprule
$X$ & Labels & $\sum_S |S|$ & $|\bigcup_S S|$ & Range of $|S|$
& $N_0$ & $N_1$ & $N_2$\\
\midrule
$A$ & 42 & 1336 & 335 & 9--96 & 56 & 76 & 72\\
$B$ & 26 & 508 & 145 & 6--46 & 43 & 59 & 58\\
\bottomrule
\end{tabular}
\end{center}
For the outermost step, $S_X(\lab{1})$ and $S_X(\lab{2})$ are
exactly $G_1(H(W))$ and $G_2(H(W))$. Thus part 3 follows directly
from the exceptional labels.

\paragraph{How the certificate was found.}
Starting from short prefixes, we extended groups by the three digit
maps. Whenever a reached group contained an earlier one, the earlier
one sufficed for that obligation. We retained inclusion-minimal
groups and enlarged the starting choices at a few short prefixes.
This search motivates the labels but is unnecessary for checking them.

\newpage
\section{Finite verification}\label{verify}

\begin{proof}[Proof of Proposition~\ref{cert}]
Compute $\A_t$ for $0\leq t\leq5$ by the recurrence of Section~2.
Their sizes in increasing order are $1,1,3,3,9,9$. In the following
pseudocode, addition of sets denotes all pairwise sums. All sets
discard duplicates. The maps $F$ and $G$ try respectively 27 and
8 digit triples per state. Divisibility in \eqref{low} is tested
before division.

\begin{small}
\begin{verbatim}
for X in {A,B}:
    C = [S_X(w) for w in the row X of Table 1]
    for S in C:
        for r in {0,1,2}:
            R = F_r(S)
            require some T in C satisfies T subset of R
        for m in {0,1}:
            for d in all words of length m+4 over {0,1,2}:
                if reverse(d) != d: continue
                if (m == 0 or middle(d) == 1) != (X == A): continue
                p = base-three value of d
                require some (a,b,c,U,L) in S satisfies
                    p + U*3^m - L in A[m+a] + A[m+b] + A[m+c]
\end{verbatim}
\end{small}
For even width the test uses the first alternative without inspecting
a middle digit. The nine centres of width four belong to $A$.
The 27 centres of width five split as nine in $A$ and eighteen in $B$.
The membership tests have $18\cdot42=756$ successes for $A$ and
$18\cdot26=468$ for $B$, with no failures. The inclusion tests have
$126$ and $78$ successes, respectively, again with no failures.
Together with the outer step in Section~\ref{data} this proves the proposition.
\end{proof}

\paragraph{Short expansions.}
Form $E=\{0\}\cup\bigcup_{t=1}^5\{x\in\A_t:x\geq 3^{t-1}\}$.
For $n=1,\ldots,5$ enumerate the words of length $n$ equal to their
reverse with nonzero first digit. Testing their values for membership
in $E+E+E$ gives respectively $2,2,6,6,18$ successes and no failures.
A zero here means an omitted term.

\paragraph{Verification and contributions.}
Lean 4.19.0 checked the universal three-term upper bound in a separate
formalization using reduced groups and explicit witnesses.
Mingon Kim set the research direction and checked and understood parts
of the proof. OpenAI Codex selected the question, developed the proof,
implemented the checks and wrote the manuscript.

\end{document}